\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=27mm]{geometry}
\usepackage{microtype}
\usepackage{needspace}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\C}{\mathbb C}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\coeffnorm}[1]{\norm{#1}_{\mathrm{c}}}
\newcommand{\ddA}{\,dA}
\newcommand{\Dp}{\Delta^2}
\DeclareMathOperator{\Area}{Area}
\hypersetup{pdftitle={A proof of Gonchar's fixed-row conjecture},pdfauthor={},pdfsubject={Padé approximation and meromorphic continuation}}
\title{A proof of Gonchar's fixed-row conjecture}
\author{}
\date{2 December 2026}

\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
We prove Gonchar's conjecture on the poles of a fixed row of the Pad\'e
table, proposed in 1981. Fix an integer $m\ge1$. If, for every
sufficiently large $n$, the reduced approximant of type $(n,m)$ has
a finite pole $\lambda_n$ with
$\lambda_n\to\lambda\in\C\setminus\{0\}$, then the underlying
formal series converges near the origin and extends meromorphically
to $\{z:|z|<|\lambda|\}$ with at most $m-1$ poles, counted with
multiplicities. The point $\lambda$ is singular for this continuation.
\end{abstract}

\section{Introduction}

Let
\begin{equation}\label{eq:series}
 F(z)=\sum_{k=0}^{\infty}a_kz^k,\qquad a_k\in\C,
\end{equation}
be a formal power series. For nonnegative integers $n,m$, polynomials
$P,Q$ satisfying
\begin{equation}\label{eq:pade-definition}
 \deg P\le n,\qquad \deg Q\le m,\qquad Q\not\equiv0,
 \qquad QF-P=O(z^{n+m+1})
\end{equation}
define the Pad\'e approximant $R_{n,m}=P/Q$.
The order condition in \eqref{eq:pade-definition} is an identity of formal
series. Such a pair exists by linear algebra, and its rational quotient
is unique. Both facts are verified in Section~\ref{sec:application}.
Throughout, a pole of $R_{n,m}$ means a pole after common factors have
been cancelled. A fixed row is the sequence $(R_{n,m})_{n\ge0}$ with
$m$ fixed.

For $r>0$, write $\mathbb D_r=\{z\in\C:|z|<r\}$. The convergence radius of
\eqref{eq:series} is denoted by $R_0(F)$. When $R_0(F)>0$, let $R_j(F)$,
for $j\ge0$, be the supremum of the radii $r$ for which the germ at zero
extends meromorphically to $\mathbb D_r$ with at most $j$ poles, counted
with multiplicities. If $R_0(F)=0$, set $R_j(F)=0$ for every $j$.
The continuations on nested disks agree by uniqueness. A boundary point
is regular if the continuation extends holomorphically to a neighborhood
of that point; otherwise it is a singular point. An interior pole is
also a singular point.

A classical starting point for the study of fixed rows is Montessus
de Ballore's convergence theorem~\cite{Montessus1902}.
In its usual form, if a germ is meromorphic
in a centered disk with exactly $m$ poles, the approximants in the $m$th
row converge locally uniformly away from those poles. Their poles
approach the poles of the germ with the corresponding multiplicities.
Gonchar developed inverse statements which recover meromorphic
continuation from the behavior of the approximating poles. In
particular, his theorem characterizes the poles in
$\mathbb D_{R_m(F)}$ by geometric attraction of Pad\'e
poles~\cite[Theorem~1]{Gonchar1982}.

In the same paper, Gonchar asked whether ordinary convergence of a
single pole along the entire row already forces a singularity. His
conjecture H1, stated in~\cite[\S2.12, p.~540]{Gonchar1982}, is the
following theorem. The Russian original appeared in 1981 and its
English translation in 1982.

\begin{theorem}\label{thm:main}
Let $F$ be the formal series \eqref{eq:series}, and fix an integer $m\ge1$.
Suppose that for every sufficiently large integer $n$ the rational
function $R_{n,m}$ has a finite pole $\lambda_n$ and
\begin{equation}\label{eq:persistent}
 \lambda_n\longrightarrow\lambda\in\C\setminus\{0\}.
\end{equation}
Then
\begin{equation}\label{eq:main-radii}
 R_0(F)>0,\qquad R_{m-1}(F)\ge|\lambda|,
\end{equation}
and $\lambda$ is a singular point of the meromorphic continuation of
the germ from $\mathbb D_{|\lambda|}$.
\end{theorem}

For $m=1$, the finite pole is $a_n/a_{n+1}$ whenever the indicated
coefficients are nonzero. The singularity conclusion is then Fabry's
ratio theorem; see~\cite[\S1]{Suetin1985}. In higher rows, several
approximating poles may move near the same point, and the coefficients
of the remaining denominator factors may vary with $n$.

Earlier inverse results of Vavilov, L\'opez Lagomasino and
Prokhorov~\cite{VLP1981} treated convergent denominators and identified
the singularity at a unique outermost limiting pole. Suetin subsequently
proved that the hypothesis of Theorem~\ref{thm:main} implies
$R_m(F)\ge|\lambda|>0$, and that $\lambda$ is a pole whenever
$|\lambda|<R_m(F)$~\cite[pp.~493--497]{Suetin1984}. Combining this
with Montessus de Ballore's theorem gives the radius conclusion in
\eqref{eq:main-radii}. The remaining issue is the singularity at a point
on the boundary $|\lambda|=R_m(F)$.

Vavilov, Prokhorov and Suetin~\cite{VPS1985} obtained local remainder
bounds under an additional condition on the scalar coefficients;
see also~\cite[\S2.2]{Suetin1985}.
In a subsequent paper, Suetin~\cite{Suetin1985} established the boundary
conclusion when all $m$ finite poles converge to nonzero limits. Its
local extension on p.~243 allows the poles outside a fixed neighborhood
of $\lambda$ to vary, provided all poles occurring inside that
neighborhood approach $\lambda$. The proof uses a local bound for
regularized Pad\'e remainders and evaluates an adjacent-approximant
identity at an approximating pole. Buslaev~\cite{Buslaev2009} developed
a generalization of Fabry's theorem for generalized Pad\'e approximants
under convergence of the full pole configuration.

The distinction between estimates away from the critical circle and
estimates across it is explicit in the work of L\'opez Lagomasino and
Zaldivar Gerpe~\cite[Lemmas~3.6--3.7]{LZ2017}. Their estimates on
compact sets inside or outside the circle allow varying denominators;
the estimate through a regular point of the circle assumes convergence
to a polynomial of degree $m$. Bosuwan's 2020
survey~\cite[Section~1, Theorems~3--4]{Bosuwan2020} states H1 as an
open conjecture and distinguishes it from Suetin's theorem for
convergent pole configurations.

Our central estimate concerns a finite sequence of polynomials $Q_j$
of degree at most $m$ whose coefficient vectors have Euclidean norm
one, holomorphic functions $h_j$ on a disk about $1$, complex
constants $c_j$, and a positive number $\rho$, related by
\begin{equation}\label{eq:intro-recurrence}
 Q_{j+1}h_j-\rho zQ_jh_{j+1}=c_j.
\end{equation}
Iteration in the direction in which $|\rho z|$ contracts bounds the
middle term by the two endpoint bounds and the scalar sources.
Area means control the logarithms of the moving polynomial factors.
They also control the thin region where $|\rho z|$ is close to one.
Two successive stages of iteration improve a subexponential
bound to a uniform bound on a smaller fixed disk.

Agmon developed a principal-index method based on regularizing
majorants. His 1949 paper constructs majorants with infinitely many
exact contacts~\cite[Chapter~I, Definition~B and Lemma~II]{Agmon1949};
see also~\cite[Definition~3.3]{Agmon1953}.
His scalar normalization theorem uses an upper bound of order
$1/n$ for the second difference of the logarithm of the
majorant~\cite[Theorem~2.2]{Agmon1953}. We give the needed majorant
construction explicitly, with infinitely many exact contacts. Applying
the local estimate to the scalar sources in
\eqref{eq:intro-recurrence} then permits the pole evaluation used in
Suetin's argument~\cite[\S2.6]{Suetin1985}.

Section~\ref{sec:preliminaries} records the meromorphic continuation
input and an inverse-polynomial estimate.
Sections~\ref{sec:window} and~\ref{sec:normalization} prove the local
normalization theorem. Section~\ref{sec:majorant} constructs the
majorant, and Section~\ref{sec:application} proves
Theorem~\ref{thm:main}.

\section{Preliminaries}\label{sec:preliminaries}

We use the following consequence of Suetin's theorem and the
pole-attraction part of Montessus de Ballore's theorem. The latter is
also stated in~\cite[\S2.5]{Gonchar1982}.

\begin{proposition}\label{prop:historical}
Under the hypotheses of Theorem~\ref{thm:main},
$R_m(F)\ge|\lambda|>0$. If $|\lambda|<R_m(F)$, then $\lambda$ is a
pole of $F$. Moreover, $F$ extends meromorphically to
$\mathbb D_{|\lambda|}$ with at most $m-1$ poles.
\end{proposition}

\begin{proof}
The first two assertions are Suetin's
theorem~\cite[pp.~493--494]{Suetin1984}, with the convention for formal
series stated there. They imply $R_0(F)>0$.
For every $0<r<|\lambda|$, the germ extends meromorphically to
$\mathbb D_r$ with at most $m$ poles. Such continuations agree on
their overlaps by the identity theorem and therefore define one
meromorphic function on $\mathbb D_{|\lambda|}$. If this function
had more than $m$ poles, a finite subcollection of total multiplicity
greater than $m$ would lie in a smaller centered disk, a contradiction.

Suppose it has exactly $m$ poles in $\mathbb D_{|\lambda|}$.
Choose $r<|\lambda|$ containing all of them, and then a slightly
larger radius still smaller than $|\lambda|$. Montessus de Ballore's
theorem implies that, for all sufficiently large $n$, the reduced
approximant $R_{n,m}$ has exactly $m$ finite poles and all of them
approach these interior poles, with multiplicities. In particular,
every such pole stays a fixed positive distance from $\lambda$.
This contradicts \eqref{eq:persistent}. Thus there are at most $m-1$
poles, as asserted.
\end{proof}

For a polynomial $P(z)=\sum_{k=0}^d b_kz^k$, put
$\coeffnorm{P}=(\sum_{k=0}^d|b_k|^2)^{1/2}$.
Adding zero coefficients leaves this norm unchanged. We write
\begin{equation}\label{eq:local-disks}
 D_R=\{z\in\C:|z-1|<R\},\qquad
 \norm{h}_{E}=\sup_{z\in E}|h(z)|.
\end{equation}
The supremum norm is used for any set $E$ on which $h$ is defined.
Here $D_R$ is centered at $1$, whereas $\mathbb D_r$ is centered at
$0$. For $H$ holomorphic at zero, $[z^k]H$ denotes its $k$th Taylor
coefficient. The notation $dA$ denotes planar Lebesgue measure. For $t>0$,
set $\log^+t=\max(0,\log t)$ and
$\log^-t=\max(0,-\log t)$, with $\log^+0=0$ and
$\log^-0=+\infty$. For real $x$, write $x^+=\max(x,0)$.

\begin{lemma}\label{lem:inverse-area}
Fix an integer $d_*\ge1$, a number $L>0$, and $0<s<2/d_*$.
There is a constant $C=C(d_*,L,s)$ such that every nonzero
polynomial $P$ of degree at most $d_*$ satisfies
\begin{equation}\label{eq:inverse-area}
 \int_{\mathbb D_L}|P(z)|^{-s}\ddA(z)
 \le C\coeffnorm{P}^{-s}.
\end{equation}
For every integer $m\ge0$, there is a number $b_m>0$ such that
$\coeffnorm{PQ}\ge b_m$ whenever $P,Q$ have degrees at most $m$
and $\coeffnorm{P}=\coeffnorm{Q}=1$.
\end{lemma}

\begin{proof}
By scaling, suppose $\coeffnorm{P}=1$. A constant polynomial then
has modulus one. For actual degree $d\ge1$, write
$P(z)=a\prod_{\nu=1}^d(z-\alpha_\nu)$. The coefficient triangle
inequality gives
\[
 1\le\sum_k|b_k|\le |a|\prod_{\nu=1}^d(1+|\alpha_\nu|).
\]
Consequently,
\begin{equation}\label{eq:inverse-factor}
 |P(z)|^{-s}\le
 \prod_{\nu=1}^d
 \left(\frac{1+|\alpha_\nu|}{|z-\alpha_\nu|}\right)^s.
\end{equation}
Put $H=2L+2$. If $|\alpha|>H$ and $|z|<L$, then
$(1+|\alpha|)/|z-\alpha|\le2$. If $|\alpha|\le H$, then
\[
 \int_{\mathbb D_L}
 \left(\frac{1+|\alpha|}{|z-\alpha|}\right)^{ds}\ddA(z)
 \le (1+H)^{ds}
       \frac{2\pi(L+H)^{2-ds}}{2-ds}.
\]
Indeed, after translation the integration region lies in
$\mathbb D_{L+H}$, and polar integration gives the displayed bound.
H\"older's inequality with $d$ equal exponents applied to
\eqref{eq:inverse-factor} now gives a uniform bound. Maximizing the
constants over $1\le d\le d_*$ proves \eqref{eq:inverse-area}.

The coefficient unit sphere in the space of polynomials of degree
at most $m$ is compact. The norm of the product is a continuous,
strictly positive function on the product of two such spheres,
because the product of two nonzero polynomials is nonzero.
It therefore has a positive minimum $b_m$.
\end{proof}

\section{A finite-window estimate}\label{sec:window}

\begin{lemma}\label{lem:window}
Fix an integer $m\ge0$ and $0<R_*<1/8$. Let $0<\delta<R\le R_*$,
let $N\ge1$ be an integer, and let $\rho>0$.
Suppose that $h_j$ is holomorphic on $D_R$
and $Q_j$ is a polynomial of degree at most $m$ with
$\coeffnorm{Q_j}=1$, for $-N\le j\le N$. Suppose also that
\begin{equation}\label{eq:window-recurrence}
 Q_{j+1}h_j-\rho zQ_jh_{j+1}=c_j,
 \qquad -N\le j<N,
\end{equation}
where $c_j\in\C$, $|c_j|\le a$, and $a>0$.
If $\norm{h_{-N}}_{D_R},\norm{h_N}_{D_R}\le M<\infty$, put
$D=\log^+(M/a)$. There is a constant $A\ge1$, depending only on
$m$ and $R_*$, such that
\begin{equation}\label{eq:window-bound}
 \log^+\frac{\norm{h_0}_{D_{R-\delta}}}{a}
 \le A\left(1+\log(N+1)+\log\frac1\delta\right)
       +\frac{AD^2}{N\delta}.
\end{equation}
The same constant applies to every $\rho>0$.
\end{lemma}

\begin{proof}
Away from the zeros of the finitely many $Q_j$, set $\psi_j=h_j/Q_j$
and $t=\rho z$. Equation~\eqref{eq:window-recurrence} becomes
$\psi_j-t\psi_{j+1}=c_j/(Q_jQ_{j+1})$.
For $|t|\le1$, iteration toward $N$ gives
\begin{equation}\label{eq:forward-window}
 h_0=Q_0t^N\frac{h_N}{Q_N}
       +Q_0\sum_{j=0}^{N-1}\frac{c_jt^j}{Q_jQ_{j+1}}.
\end{equation}
For $|t|\ge1$, iteration toward $-N$ gives
\begin{equation}\label{eq:backward-window}
 h_0=Q_0t^{-N}\frac{h_{-N}}{Q_{-N}}
       -Q_0\sum_{k=1}^{N}\frac{c_{-k}t^{-k}}{Q_{-k}Q_{-k+1}}.
\end{equation}
The disk $D_R$ excludes zero, so these expressions are defined wherever
the polynomial denominators are nonzero.

Set
\[
 B(z)=\max\left(1,\max_{-N\le j\le N}|Q_j(z)|^{-1}\right),
 \quad u(z)=|\log|\rho z||,
 \quad C_Q=\sqrt{m+1}(1+R_*)^m.
\]
The coefficient normalization gives $|Q_0(z)|\le C_Q$ on $D_R$.
In the selected direction, every source weight has modulus at most
one and the endpoint weight has modulus $e^{-Nu(z)}$.
Since $B\ge1$ and $M/a\le e^D$, equations
\eqref{eq:forward-window}--\eqref{eq:backward-window} imply
\[
 \frac{|h_0(z)|}{a}
 \le C_Q\bigl(B(z)e^{D-Nu(z)}+NB(z)^2\bigr)
 \le C_Q(N+1)B(z)^2e^{(D-Nu(z))^+}.
\]
The last right-hand side is at least one,
and therefore
\begin{equation}\label{eq:pointwise-log}
 \log^+\frac{|h_0(z)|}{a}
 \le\log C_Q+\log(N+1)+2\log B(z)+(D-Nu(z))^+.
\end{equation}

\smallskip\noindent\emph{Polynomial factors.}
For a coefficient-normalized polynomial
$Q(z)=b\prod_{\nu=1}^d(z-\alpha_\nu)$, $d\le m$, the coefficient
triangle inequality gives $|b|\prod_\nu(1+|\alpha_\nu|)\ge1$.
For $|z|\le1+R_*$, writing $v=|z-\alpha|$, we have
$1+|\alpha|\le2+R_*+v$ and hence
\[
 \frac{|z-\alpha|}{1+|\alpha|}
 \ge\frac{\min(1,|z-\alpha|)}{3+R_*}.
\]
It follows that
\begin{equation}\label{eq:polynomial-log}
 \log^-|Q(z)|\le m\log(3+R_*)
       +\sum_{\nu=1}^d\log^+\frac1{|z-\alpha_\nu|}.
\end{equation}
For degree zero, $|Q|=1$ and the same inequality holds.

List the roots of $Q_{-N},\ldots,Q_N$, with multiplicities. Their
total number $K$ is at most $m(2N+1)$. Let $W(z)$ be the maximum
of $\log^+(1/|z-\alpha|)$ over this list, and set $W=0$ if the
list is empty. Then \eqref{eq:polynomial-log} gives
$\log B\le m\log(3+R_*)+mW$.

Fix $w\in D_{R-\delta}$ and let $E=\{z:|z-w|<\delta\}$.
Its closure is contained in $D_R$. Write
$\langle g\rangle_E=(\pi\delta^2)^{-1}\int_E g\ddA$.
For $s\ge0$, the set $\{W>s\}$ is covered by $K$ disks of radius
$e^{-s}$. When $K\ge1$, integration of this area bound gives
\begin{align}
 \langle W\rangle_E
 &\le\int_0^\infty
       \min\left(1,\frac{Ke^{-2s}}{\delta^2}\right)ds\notag\\
 &=\log(1/\delta)+\tfrac12\log K+\tfrac12.
 \label{eq:root-mean}
\end{align}
The equality follows by splitting at $s=\log(\sqrt K/\delta)>0$.
For $K=0$ the integral is zero. Thus, when $m\ge1$,
\begin{equation}\label{eq:B-mean}
 \langle\log B\rangle_E
 \le C_m+m\log(1/\delta)+\frac m2\log(N+1).
\end{equation}
For $m=0$, $B=1$.

\smallskip\noindent\emph{The critical region.}
Write $z=x+iy$ and $v(z)=\log|\rho z|$. On $D_R$,
\begin{equation}\label{eq:strip-derivative}
 \partial_xv=\frac{x}{x^2+y^2}
 \ge\kappa:=\frac{1-R_*}{(1+R_*)^2}>0.
\end{equation}
On each horizontal section of $E$, the set $|v|<s$ has length at
most $2s/\kappa$. The height of $E$ is $2\delta$, so
\[
 \Area\bigl(E\cap\{u<s\}\bigr)\le4\delta s/\kappa.
\]
Writing $\mathbf1_A$ for the indicator of a set $A$, the identity
$(D-Nu)^+=N\int_0^{D/N}\mathbf1_{\{u<s\}}\,ds$ now yields
\begin{equation}\label{eq:strip-mean}
 \langle(D-Nu)^+\rangle_E
 \le N\int_0^{D/N}\frac{4s}{\pi\kappa\delta}\,ds
 =\frac{2D^2}{\pi\kappa N\delta}.
\end{equation}
These bounds hold for every position of the circle $|\rho z|=1$.

Finally, $\log^+(|h_0|/a)$ is subharmonic. Apply its area submean
inequality at $w$ to \eqref{eq:pointwise-log}, and use
\eqref{eq:B-mean} and~\eqref{eq:strip-mean}. The exceptional
polynomial zeros have area zero, and their logarithms are integrable
by \eqref{eq:root-mean}. Taking the supremum over $w$ proves
\eqref{eq:window-bound}.
\end{proof}

\Needspace{12\baselineskip}
\section{Local analytic normalization}\label{sec:normalization}

For a real sequence $\ell_n$, write
$\Dp\ell_n=\ell_{n+1}-2\ell_n+\ell_{n-1}$.

\begin{theorem}\label{thm:normalization}
Fix an integer $m\ge0$ and $0<R_*<1/8$. For all sufficiently large $n$, let
$h_n$ be holomorphic on $D_{R_*}$ and let $Q_n$ be a polynomial of
degree at most $m$ with $\coeffnorm{Q_n}=1$. Suppose
\begin{equation}\label{eq:normalization-recurrence}
 Q_{n+1}h_n-zQ_nh_{n+1}=c_n,
 \qquad c_n\in\C.
\end{equation}
Let $p_n>0$ satisfy, for all sufficiently large $n$,
\begin{equation}\label{eq:majorant-hypotheses}
 |c_n|\le p_n,\qquad \Dp\log p_n\le\frac Cn,
\end{equation}
where $C$ is fixed. If
\begin{equation}\label{eq:subexponential-hypothesis}
 \log^+\norm{h_n/p_n}_{D_{R_*}}=o(n),
\end{equation}
with finite norms, then $h_n/p_n$ is uniformly bounded on
$D_{R_*/2}$ for all sufficiently large $n$.
\end{theorem}

\begin{proof}
Increase $C$ to be nonnegative. All constants chosen below are
independent of the large integer $n$ at which the estimate is sought.
Put
\[
 \ell_k=\log p_k,\qquad d_k=\ell_{k+1}-\ell_k,
 \qquad \mu_k=\tfrac12(d_k+d_{k-1}),\qquad \rho_k=e^{\mu_k}.
\]
Each $\rho_k$ is positive, and Lemma~\ref{lem:window} applies to
these multipliers with the same constant $A$.

\subsection*{A bound on a shorter interval and disk}

Reserve the index range $[n/4,2n]$. On that range,
$d_t-d_{t-1}\le4C/n$. Whenever the indices used below stay in this
range, summation gives
\begin{equation}\label{eq:signed-envelope}
 \ell_{k+j}-\ell_k-\mu_kj\le C_0j^2/n,
 \qquad j\in\mathbb Z,
\end{equation}
where one may take $C_0=2C$. Indeed, for $j\ge1$,
\[
 \ell_{k+j}-\ell_k-\mu_kj
 =\sum_{r=0}^{j-1}(d_{k+r}-\mu_k)
 \le\frac{4C}{n}\sum_{r=0}^{j-1}(r+\tfrac12)
 =\frac{2Cj^2}{n}.
\]
For $j=-q\le-1$,
\[
 \ell_{k-q}-\ell_k+\mu_kq
 =\sum_{r=1}^{q}(\mu_k-d_{k-r})
 \le\frac{4C}{n}\sum_{r=1}^{q}(r-\tfrac12)
 =\frac{2Cq^2}{n}.
\]
Both estimates use only the upper bound in
\eqref{eq:majorant-hypotheses}.

Suppose that on an integer interval $I$ and a disk $D_R$ one has
\begin{equation}\label{eq:current-depth}
 \log^+\norm{h_k/p_k}_{D_R}\le D\qquad(k\in I).
\end{equation}
For a center $k$ with $[k-N,k+N]\cap\mathbb Z\subset I$, define
\[
 x_j=\frac{h_{k+j}}{p_k\rho_k^j},\qquad -N\le j\le N.
\]
Its recurrence has multiplier $\rho_kz$ and source
$c_{k+j}/(p_k\rho_k^j)$. Equation~\eqref{eq:signed-envelope}
bounds every source by $a=\exp(C_0N^2/n)$ and both endpoints by
$M=\exp(D+C_0N^2/n)$. For $a\ge1$ and $X\ge0$,
$\log^+(aX)\le\log a+\log^+X$. Since $\log(M/a)=D$,
Lemma~\ref{lem:window} and this inequality give
\begin{equation}\label{eq:depth-update}
 \log^+\norm{h_k/p_k}_{D_{R-\delta}}
 \le A\left(1+\log(N+1)+\log\frac1\delta\right)
       +\frac{C_0N^2}{n}+\frac{AD^2}{N\delta}.
\end{equation}
This bound holds simultaneously for every center whose window is
contained in $I$.

\subsection*{First iteration: a logarithmic bound}

Start from
\[
 I_0=[\lfloor n/2\rfloor,\lceil3n/2\rceil]\cap\mathbb Z,
 \qquad
 D_0=\max\left(1,\max_{k\in I_0}
       \log^+\norm{h_k/p_k}_{D_{R_*}}\right).
\]
Hypothesis~\eqref{eq:subexponential-hypothesis} implies $D_0=o(n)$.
More explicitly, if $g(k)=\log^+\norm{h_k/p_k}_{D_{R_*}}$, then
for large $n$,
\[
 \frac{D_0}{n}\le\frac1n+
       2\sup_{k\ge\lfloor n/2\rfloor}\frac{g(k)}k\longrightarrow0.
\]
Choose
\begin{equation}\label{eq:phase1-constants}
 b=\frac1{4\sqrt{1+C_0}},\qquad
 c=\max\{b+1,16A/b\},\qquad
 L_n=4(A+1)(1+\log n).
\end{equation}
Whenever the current guaranteed upper bound $D$ exceeds $L_n$, take
\begin{equation}\label{eq:phase1-parameters}
 N=\lfloor b\sqrt{nD}\rfloor,
 \qquad\delta=c\sqrt{D/n}.
\end{equation}
Delete $N$ indices from each end of the current interval and reduce
the disk radius by $\delta$.
For $n\ge4/b^2$ and $D>L_n\ge1$,
\[
 \tfrac b2\sqrt{nD}\le N\le b\sqrt{nD},\qquad
 \frac{C_0N^2}{n}\le\frac D{16},\qquad
 \frac{AD^2}{N\delta}\le\frac D8.
\]
Also,
\[
 \frac{N+1}{\delta}
 \le\frac{b\sqrt{nD}+1}{c\sqrt{D/n}}\le n,
\]
because $\sqrt{nD}\ge1$ and $c\ge b+1$. Thus the logarithmic
term in \eqref{eq:depth-update} is at most
$A(1+\log n)\le D/4$. The new bound is consequently at most
\begin{equation}\label{eq:phase1-halving}
 \frac{D}{16}+\frac D8+\frac D4=\frac{7D}{16}\le\frac D2.
\end{equation}
Use $D/2$ as the next guaranteed upper bound and repeat until the
bound $E$ satisfies $E\le L_n$. If $D_0\le L_n$, this iteration
is empty and $E=D_0$.

Index the steps in this stage by $j=0,1,\ldots$, and let
$N_j,\delta_j$ be the parameters chosen with input bound
$D=D_0 2^{-j}$. Put $q=1-2^{-1/2}$.
Since the guaranteed bounds form an exact
geometric progression, every prefix of the iteration, including any
proposed next step, satisfies
\begin{equation}\label{eq:phase1-budget}
 \sum N_j\le\frac bq\sqrt{nD_0}=o(n),
 \qquad
 \sum\delta_j\le\frac cq\sqrt{D_0/n}=o(1).
\end{equation}
For all sufficiently large $n$, its total radius loss is at most
$R_*/4$.

\subsection*{Second iteration: a fixed bound}

Choose a fixed $H>1$ such that
\begin{equation}\label{eq:threshold}
 H\ge8/R_*,\qquad
 A(2+\log3+4\log t)+1\le t/2\quad(t\ge H).
\end{equation}
For instance, take
\[
 H=\left\lceil\max\{2,8/R_*,256A^2,4[A(2+\log3)+1]\}\right\rceil.
\]
To check this choice, use $\log t\le\sqrt t$ for $t\ge1$;
the last two terms in the maximum bound the logarithmic contribution
and the constant contribution by $t/4$ each.

If $E\le H$, stop. Otherwise, while $H<D\le E\le L_n$, take
\begin{equation}\label{eq:phase2-parameters}
 N=\lceil D^3\rceil,\qquad\delta=D^{-1}.
\end{equation}
Here $D^3\le N\le2D^3$ and $N+1\le3D^3$. For large $n$,
$4C_0L_n^6/n\le1$. The last two terms in
\eqref{eq:depth-update} are therefore at most $1$ and $A$,
respectively. The new bound is at most
\begin{equation}\label{eq:phase2-halving}
 A(2+\log3+4\log D)+1\le D/2.
\end{equation}
Again use $D/2$ as the next guaranteed bound.

In this stage, write $E_j=E2^{-j}$ for the input to step $j$, and
let $N_j=\lceil E_j^3\rceil$ and $\delta_j=E_j^{-1}$.
For any nonempty prefix of $J$ executed steps, its last input satisfies
$E_{J-1}>H$. Summing the reciprocal bounds backward gives
\begin{equation}\label{eq:phase2-radius}
 \sum_{j=0}^{J-1}\delta_j
 =\frac1{E_{J-1}}\sum_{k=0}^{J-1}2^{-k}
 <\frac2H\le R_*/4.
\end{equation}
The same estimate holds for a prefix with its proposed next step
included. The index loss is bounded by
\begin{equation}\label{eq:phase2-indices}
 \sum_{j=0}^{J-1}N_j
 \le2\sum_{j\ge0}(E2^{-j})^3
 =\frac{16}{7}E^3\le\frac{16}{7}L_n^3=o(n).
\end{equation}

Equations~\eqref{eq:phase1-budget}, \eqref{eq:phase2-radius} and
\eqref{eq:phase2-indices} justify every step by induction. For all
large $n$, every prefix including its proposed next step loses at
most $R_*/2$ of radius and less than $n/4$ indices at each end.
The new interval therefore contains
$[3n/4,5n/4]\cap\mathbb Z$, and every window centered there is
contained in the preceding interval. All indices used stay in
$[n/4,2n]$. The new radius is at least $R_*/2$, so each proposed
decrement is smaller than the current radius. Thus
\eqref{eq:signed-envelope} and~\eqref{eq:depth-update} apply
at every step.

Both iterations contain finitely many halvings. The center $n$
survives, and at the end
\[
 \log^+\norm{h_n/p_n}_{D_{R_*/2}}\le H.
\]
The number $H$ depends only on $m,R_*,C$, whereas the starting
index may depend on the sequences. This proves the theorem.
\end{proof}

\section{A majorant with exact contacts}\label{sec:majorant}

\begin{lemma}\label{lem:contact}
Let $(w_n)_{n\ge1}$ be finite nonnegative real numbers such that
$\limsup_{n\to\infty}w_n^{1/n}=1$. There is a positive sequence
$p_n$ and a sequence $n_j\to\infty$ satisfying
\begin{equation}\label{eq:contact}
 p_n\ge w_n,\qquad p_{n_j}=w_{n_j}>0,
\end{equation}
and
\begin{equation}\label{eq:contact-regularity}
 \log p_n=o(n),\qquad
 \Dp\log p_n\le\frac{\varepsilon_n}{n}\quad(n\ge2),
 \qquad \varepsilon_n\longrightarrow0,\quad\varepsilon_n\ge0.
\end{equation}
The sequence can also be chosen with $p_{n+1}/p_n\to1$.
\end{lemma}

\begin{proof}
Choose increasing positive integers $k_j$ with $w_{k_j}>0$ and
$w_{k_j}^{1/k_j}\to1$. Set
\[
 \beta_j=\frac{\max(\log(k_j/w_{k_j}),0)}{k_j}+k_j^{-1/2}.
\]
Then $\beta_j\to0$. For $x\ge0$, put
$\epsilon(x)=\sup\{\beta_j:k_j\ge x\}$. This is bounded,
nonnegative, nonincreasing, and tends to zero; it is constant on
$[0,k_1]$. Define
\begin{equation}\label{eq:B-construction}
 \tau(x)=\frac1x\int_0^x\epsilon(t)\,dt\quad(x>0),
 \qquad B(x)=\int_0^x\tau(t)\,dt,
\end{equation}
with $\tau(0)=\epsilon(0)$. Since $\epsilon$ is decreasing,
$\tau(x)\ge\epsilon(x)$, and, almost everywhere on $(0,\infty)$,
\begin{equation}\label{eq:B-curvature}
 B'(x)=\tau(x),\qquad
 0\le -xB''(x)=\tau(x)-\epsilon(x)\le\tau(x).
\end{equation}
The function $\tau$ is continuous and locally absolutely continuous
away from zero. Thus $B$ is increasing and concave, and
$B'$ has no singular part in its derivative on compact subintervals
of $(0,\infty)$. Ces\`aro averaging gives $\tau(x)\to0$ and
$B(x)/x\to0$.

For $0\le t\le k_j$, $\epsilon(t)\ge\beta_j$. Therefore
\begin{equation}\label{eq:B-contact-growth}
 B(k_j)\ge k_j\tau(k_j)\ge k_j\beta_j
 \ge\log(k_j/w_{k_j}).
\end{equation}
Set $f_n=B(n)+\log w_n$, using $\log0=-\infty$.
Then $\limsup f_n/n=0$ and
$f_{k_j}\ge\log k_j$, so the data $(f_n)$ are unbounded above.
For $t>0$, define
\begin{equation}\label{eq:support-majorant}
 b(t)=\max\left(0,\sup_{n\ge1}(f_n-tn)\right),
 \qquad C(x)=\inf_{t>0}\bigl(tx+b(t)\bigr)\quad(x\ge0).
\end{equation}
For each fixed $t>0$, the upper limiting slope of $f_n$ is zero,
so $f_n-tn\to-\infty$ and $b(t)<\infty$.
The function $C$ is finite, nonnegative, nondecreasing, and concave,
being the infimum of affine functions with positive slopes.
Every such affine function majorizes the data at integer points;
hence $C(n)\ge f_n$. Since
$0\le C(x)\le tx+b(t)$ for every $t>0$, one has $C(x)/x\to0$.

For sufficiently small $t>0$, $b(t)>0$, and the supremum defining
it is attained at a finite integer $n_t$.
Here $f_{n_t}$ is finite, so $w_{n_t}>0$. At this index,
\[
 f_{n_t}\le C(n_t)\le tn_t+b(t)=f_{n_t}.
\]
Thus $C(n_t)=f_{n_t}$. Since the data are unbounded above,
$b(t)\to\infty$ as $t\downarrow0$. More explicitly, for any
$M>0$ choose $n$ with $f_n>2M$ and then take $t<M/n$.
This gives $b(t)>M$. A fixed finite set of indices has bounded
values of $f_n-tn$ as $t\downarrow0$, so the maximizing indices
$n_t$ escape every finite set. Choose a subsequence of them
increasing to infinity.

Now set
\[
 p_n=\exp(C(n)-B(n)).
\]
The inequality $C(n)\ge B(n)+\log w_n$ gives majorization,
and the selected contact indices give \eqref{eq:contact}.
Sublinearity of $B$ and $C$ implies $\log p_n=o(n)$.
The increments $C(n+1)-C(n)$ are nonnegative and decreasing by
concavity, and their limit is zero because $C(n)/n\to0$.
Also $B(n+1)-B(n)\to0$ since $B'=\tau\to0$.
Thus $\log(p_{n+1}/p_n)\to0$.

Finally, $\Dp C(n)\le0$. For $n\ge2$, the triangular-kernel
formula for the second difference, justified by the local absolute
continuity of $B'$, gives
\begin{align*}
 -\Dp B(n)
 &=\int_{-1}^{1}(1-|t|)(-B''(n+t))\,dt\\
 &\le\frac{\tau(n-1)}{n-1}.
\end{align*}
Consequently,
\[
 \Dp\log p_n\le-\Dp B(n)
 \le\frac{\tau(n-1)}{n-1}=o(1/n).
\]
Taking $\varepsilon_1=0$ and $\varepsilon_n=n\tau(n-1)/(n-1)$
for $n\ge2$ proves
\eqref{eq:contact-regularity}.
\end{proof}

\section{Proof of the conjecture}\label{sec:application}

\subsection{Reduction and adjacent approximants}

Proposition~\ref{prop:historical} proves the radius assertions in
Theorem~\ref{thm:main} and proves the singularity assertion when
$|\lambda|<R_m(F)$. It remains to treat $|\lambda|=R_m(F)$.
The change of variable $z=\lambda w$ sends the formal series to
$F(\lambda w)$ and the approximant $R_{n,m}(z)$ to
$R_{n,m}(\lambda w)$. This follows directly from
\eqref{eq:pade-definition} and uniqueness of the rational quotient.
It sends the selected poles to $\lambda_n/\lambda$ and divides every
meromorphy radius by $|\lambda|$. We may therefore use the notation
$F,\lambda_n$ for the scaled objects and assume
\begin{equation}\label{eq:boundary-case}
 R_m(F)=1,\qquad \lambda_n\longrightarrow1.
\end{equation}
Suppose that $F$ extends holomorphically across $1$. We derive a
contradiction.

For each $n$, choose polynomials $P_n,Q_n$ satisfying
\begin{equation}\label{eq:full-contact}
 \deg P_n\le n,\qquad \deg Q_n\le m,\qquad
 \coeffnorm{Q_n}=1,\qquad
 Q_nF-P_n=O(z^{n+m+1}).
\end{equation}
To verify existence and uniqueness, write
$Q_n(z)=\sum_{j=0}^m q_{n,j}z^j$, and set $a_k=0$ for $k<0$.
The conditions
\[
 \sum_{j=0}^m q_{n,j}a_{k-j}=0,
 \qquad k=n+1,\ldots,n+m,
\]
are $m$ homogeneous linear equations in $m+1$ unknowns. A nonzero
solution exists. Take $P_n$ to be the Taylor polynomial of $Q_nF$
through degree $n$, and multiply both polynomials by the same
constant to obtain the normalization in \eqref{eq:full-contact}.
If $P,Q$ and $\widetilde P,\widetilde Q$ both satisfy the order and
degree conditions for this index, then
\[
 P\widetilde Q-\widetilde P Q=O(z^{n+m+1}).
\]
Its degree is at most $n+m$, so it vanishes identically. Thus the
rational quotient is $R_{n,m}$. We retain the polynomials in
\eqref{eq:full-contact}, including their common factors.

On a sufficiently small fixed neighborhood of $1$, define
\begin{equation}\label{eq:remainders}
 h_n(z)=\frac{Q_n(z)F(z)-P_n(z)}{z^{n+m+1}}.
\end{equation}
These functions are holomorphic there. The polynomial
$Q_nP_{n+1}-Q_{n+1}P_n$ has degree at most $n+m+1$. The two
order conditions in \eqref{eq:full-contact} show that it vanishes
to order at least $n+m+1$ at zero. Hence there is a scalar $c_n$
such that
\begin{equation}\label{eq:cross-product}
 Q_nP_{n+1}-Q_{n+1}P_n=c_nz^{n+m+1}.
\end{equation}
Substitution in \eqref{eq:remainders} gives the exact identities
\begin{align}
 Q_{n+1}h_n-zQ_nh_{n+1}&=c_n,
 \label{eq:adjacent-recurrence}\\
 R_{n+1,m}-R_{n,m}
 &=\frac{c_nz^{n+m+1}}{Q_nQ_{n+1}}.
 \label{eq:adjacent-difference}
\end{align}
The first identity holds between holomorphic functions near $1$;
the second is an identity of rational functions.

\subsection{Subexponential bounds near the boundary point}

By Proposition~\ref{prop:historical}, $F$ has at most $m-1$ poles
in $\mathbb D_1$. Let $T$ be the polynomial whose zeros are these
poles, with their multiplicities; take $T=1$ if there are none.
Then
\[
 \deg T\le m-1,\qquad T(0)T(1)\ne0,
 \qquad G=TF
\]
is holomorphic in $\mathbb D_1$ and in a neighborhood of $1$.
The two definitions agree on their overlap by the assumed
holomorphic continuation. Multiplication of
\eqref{eq:full-contact} by $T$ yields
\[
 Q_nG-TP_n=O(z^{n+m+1}),\qquad \deg(TP_n)\le n+m.
\]
Thus $TP_n$ is exactly the Taylor polynomial of $Q_nG$ through
degree $n+m$.

Choose $0<R_*<1/8$ so that
$K=\overline{D_{R_*}}$ lies strictly inside the neighborhood of
holomorphy of $G$ and $F$, and so that $T$ has no zeros near $K$.
For each $\rho<1$ sufficiently close to $1$, choose
$\rho<\rho'<1$ and a fixed small $R'>R_*$ such that
$\overline{D_{R'}}$ remains in that neighborhood and the disks
$\mathbb D_{\rho'}$ and $D_{R'}$ overlap. Let $\Gamma$ be the
positively oriented outer boundary of their union. It is a
piecewise smooth Jordan curve, lies in the domain of $G$, and
encloses both $0$ and $K$. Its points satisfy $|\zeta|\ge\rho'>\rho$:
the exposed part of the circle about $1$ lies outside
$\mathbb D_{\rho'}$. Also $\operatorname{dist}(K,\Gamma)>0$.

If $H$ is holomorphic on and inside $\Gamma$, the Cauchy formula
and the finite geometric identity give, for $N\ge1$,
\begin{equation}\label{eq:cauchy-tail}
 \frac{H(z)-\sum_{k=0}^{N-1}[z^k]H\,z^k}{z^N}
 =\frac{1}{2\pi i}\int_\Gamma
       \frac{H(\zeta)}{\zeta^N(\zeta-z)}\,d\zeta.
\end{equation}
At $z=0$ the left side is interpreted by its removable value.
Indeed,
\[
 \frac1{\zeta-z}-\sum_{k=0}^{N-1}\frac{z^k}{\zeta^{k+1}}
 =\frac{z^N}{\zeta^N(\zeta-z)},
\]
and integration proves \eqref{eq:cauchy-tail} throughout the
interior of $\Gamma$. Apply it to $H=Q_nG$ and $N=n+m+1$.
The coefficient normalization bounds $Q_n$ uniformly on $\Gamma$,
and $T$ is bounded away from zero on $K$. It follows that
\[
 \norm{h_n}_K\le C_\rho\rho^{-n}.
\]
For each such $\rho$ this gives
$\limsup n^{-1}\log^+\norm{h_n}_K\le-\log\rho$.
Letting $\rho\uparrow1$, we obtain
\begin{equation}\label{eq:subexp-remainders}
 \log^+\norm{h_n}_K=o(n).
\end{equation}

\subsection{The exponential scale of the scalar sources}

We prove
\begin{equation}\label{eq:source-radius}
 \limsup_{n\to\infty}|c_n|^{1/n}=1.
\end{equation}
Evaluation of \eqref{eq:adjacent-recurrence} at $1$, the uniform
bound for $Q_n(1)$, and \eqref{eq:subexp-remainders} give the
upper bound. If the limsup were less than one, there would be
$0<\eta<1$ and $C<\infty$ such that $|c_n|\le C\eta^n$
for all sufficiently large $n$. Choose an integer $n_0$ such that
this estimate holds for every $n\ge n_0$. Choose
\[
 1<L<\eta^{-1},\qquad 0<s<\frac1{2m+1}.
\]
In particular, $s<1$ and $2ms<2$.
The product $Q_nQ_{n+1}$ has degree at most $2m$ and coefficient
norm at least $b_m$. Lemma~\ref{lem:inverse-area} therefore gives
\[
 \int_{\mathbb D_L}|Q_nQ_{n+1}|^{-s}\ddA\le C_1.
\]
Consequently \eqref{eq:adjacent-difference} implies
\begin{equation}\label{eq:summable-differences}
 \sum_{n\ge n_0}\int_{\mathbb D_L}
       |R_{n+1,m}-R_{n,m}|^s\ddA
 \le C_2\sum_{n\ge n_0}(\eta L)^{ns}<\infty.
\end{equation}

Here $L^s(\mathbb D_L)$ consists of measurable functions $u$ for
which $\int_{\mathbb D_L}|u|^s\ddA<\infty$, with functions equal
almost everywhere identified. Each $R_{n,m}$ belongs to this space,
since its poles have order at most $m$ and
$ms<2$. Values at the finitely many poles may be assigned
arbitrarily when taking area integrals. By
\eqref{eq:summable-differences}, for almost every $z$ the series
$\sum_n|R_{n+1,m}(z)-R_{n,m}(z)|^s$ is finite. Such a sequence of
differences is also absolutely summable: only finitely many terms
can exceed one, and $t\le t^s$ for $0\le t\le1$.
The telescoping series therefore defines a measurable limit $U$
almost everywhere. Apply $|u+v|^s\le|u|^s+|v|^s$ to each finite
tail and then use Fatou's lemma to obtain
\begin{equation}\label{eq:Ls-tail}
 \int_{\mathbb D_L}|U-R_{N,m}|^s\ddA
 \le\sum_{n\ge N}\int_{\mathbb D_L}
          |R_{n+1,m}-R_{n,m}|^s\ddA\longrightarrow0.
\end{equation}
The same inequality with $N=n_0$ shows $U\in L^s(\mathbb D_L)$.

The coefficient unit sphere in degree at most $m$ is compact.
Select a subsequence $Q_{n_j}$ converging coefficientwise to a
polynomial $Q$ with $\coeffnorm Q=1$. The convergence is uniform
on $\overline{\mathbb D_L}$, and the polynomials $Q_{n_j}$ are
uniformly bounded there by a constant $B_L$. Since
$P_{n_j}=Q_{n_j}R_{n_j,m}$ almost everywhere, we have
\begin{align*}
 \int_{\mathbb D_L}|P_{n_j}-QU|^s\ddA
 &\le B_L^s\int_{\mathbb D_L}|R_{n_j,m}-U|^s\ddA\\
 &\quad+\norm{Q_{n_j}-Q}_{\mathbb D_L}^{s}
                    \int_{\mathbb D_L}|U|^s\ddA
 \longrightarrow0.
\end{align*}
For a compact set $E\subset\mathbb D_L$, choose $r>0$ such that
every disk of radius $r$ centered in $E$ lies in $\mathbb D_L$.
Subharmonicity of the absolute $s$-power of a holomorphic function
then gives
\begin{equation}\label{eq:Ls-to-uniform}
 \sup_{z\in E}|P_{n_j}(z)-P_{n_k}(z)|^s
 \le\frac1{\pi r^2}\int_{\mathbb D_L}
                      |P_{n_j}-P_{n_k}|^s\ddA.
\end{equation}
The right side tends to zero by the preceding $L^s$ convergence
and the same subadditivity inequality. Hence $P_{n_j}$ converges
locally uniformly to a holomorphic function $A$ on $\mathbb D_L$.
Uniqueness of the almost-everywhere limit gives $A=QU$ almost
everywhere, and therefore $U=A/Q$ almost everywhere.

It remains to identify the germ of $A/Q$. Write
$Q(z)=\sum_{r=0}^m q_rz^r$. For each fixed $k\ge0$,
\eqref{eq:full-contact} gives, for all sufficiently large $j$,
\[
 [z^k]P_{n_j}=\sum_{r=0}^{\min(k,m)}q_{n_j,r}a_{k-r}.
\]
Local uniform convergence near zero, followed by the Cauchy
coefficient formula, gives
\[
 [z^k]A=\sum_{r=0}^{\min(k,m)}q_ra_{k-r}=[z^k](QF).
\]
The series $F$ is convergent near zero by
Proposition~\ref{prop:historical}, so $A=QF$ on that neighborhood.
If $Q$ vanishes at zero, this identity supplies the same zero of
$A$ with at least the same multiplicity. Thus $A/Q$ has a
removable singularity at zero and equals the original germ.
It is meromorphic on $\mathbb D_L$, with at most $m$ poles counted
with multiplicities, since $Q$ is a nonzero polynomial of degree
at most $m$. This contradicts $R_m(F)=1<L$ and proves
\eqref{eq:source-radius}.

\subsection{Normalization and evaluation at the poles}

Apply Lemma~\ref{lem:contact} to $w_n=|c_n|$, using
\eqref{eq:source-radius}. We obtain positive numbers $p_n$ such
that
\begin{equation}\label{eq:source-contacts}
 |c_n|\le p_n,\qquad \log p_n=o(n),\qquad
 \Dp\log p_n\le\frac{\varepsilon_n}{n},\quad
 \varepsilon_n\to0,
\end{equation}
and infinitely many indices $n_j\to\infty$ with
\begin{equation}\label{eq:exact-source-contacts}
 |c_{n_j}|=p_{n_j}>0.
\end{equation}
Moreover, \eqref{eq:subexp-remainders} gives
\[
 \log^+\norm{h_n/p_n}_{D_{R_*}}
 \le \log^+\norm{h_n}_K+\log^+(1/p_n)=o(n).
\]
Equations \eqref{eq:adjacent-recurrence} and
\eqref{eq:source-contacts} satisfy all hypotheses of
Theorem~\ref{thm:normalization}. Thus, for a constant $M$ and all
sufficiently large $n$,
\begin{equation}\label{eq:uniform-remainders}
 \norm{h_n/p_n}_{D_{R_*/2}}\le M.
\end{equation}

The chosen genuine pole $\lambda_n$ is a zero of every denominator
representing $R_{n,m}$, in particular of $Q_n$. For large $n$ it
lies in $D_{R_*/2}$. Evaluation of
\eqref{eq:adjacent-recurrence} there yields
\begin{equation}\label{eq:evaluate-pole}
 c_n=Q_{n+1}(\lambda_n)h_n(\lambda_n).
\end{equation}
Also $Q_{n+1}(\lambda_{n+1})=0$. The coefficient normalization
gives the explicit derivative bound
\[
 |Q_{n+1}'(z)|
 \le\left(\sum_{r=1}^m r^2(9/8)^{2r-2}\right)^{1/2}
 =:C_m\qquad(z\in D_{R_*}).
\]
The line segment joining $\lambda_n$ to $\lambda_{n+1}$ lies in
this convex disk for all large $n$. Integration of the derivative
along it gives
\[
 |Q_{n+1}(\lambda_n)|
 \le C_m|\lambda_n-\lambda_{n+1}|\longrightarrow0.
\]
Combining this estimate with \eqref{eq:evaluate-pole} and
\eqref{eq:uniform-remainders}, we find
\[
 \frac{|c_n|}{p_n}
 \le M C_m|\lambda_n-\lambda_{n+1}|\longrightarrow0.
\]
At every index in \eqref{eq:exact-source-contacts}, however, this
ratio is one. This contradiction proves that $1$ is singular in
\eqref{eq:boundary-case}. Reversing the scaling and using
Proposition~\ref{prop:historical} proves Theorem~\ref{thm:main}.
\hfill$\square$

\end{document}